\documentclass[12pt]{article}
\usepackage[letterpaper,textwidth=5.84in,textheight=8.12in,top=1.38in,headheight=16pt,headsep=22pt,footskip=32pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,xcolor}
\definecolor{ink}{HTML}{18314B}
\definecolor{accent}{HTML}{0E6265}
\usepackage[linkcolor=accent,citecolor=accent,urlcolor=accent,colorlinks=true]{hyperref}
\hypersetup{pdftitle={Reconstruction from a first gap},pdfauthor={Jaden Wong},pdfsubject={Long spacings, optimal mixing and the cost of sampling}}
\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\newcommand{\lead}[1]{\par\medskip\noindent\textcolor{accent}{\textbf{#1}}\enspace}

\newcommand{\E}{\mathbb E}

\selectfont
\begin{document}
\thispagestyle{plain}
\noindent{\color{accent}\small\scshape Combinatorial probability}\par
\vspace{.8em}
\noindent{\color{ink}\huge\bfseries Reconstruction from a first gap\par}
\vspace{.55em}
\noindent{\Large Long spacings, optimal mixing and the cost of sampling\par}
\vspace{.9em}
\noindent Contributed by Jaden Wong \hfill {\small MSC 2020 \enspace 05A40}\par
\vspace{.6em}
{\color{accent}\hrule height 1pt}

\begin{abstract}
Choose a random subset of an ordered point set on the line. Record the distance between its first two points, censoring distances at most half the span. We determine the minimum sup norm separation of the resulting long-gap profiles for every law of the subset size. A uniform choice of three objects after adjoining one sentinel uniquely maximizes this separation among size laws. The decoder subtracts contributions from previously recovered points and reads two membership bits at a time. For the maximizing law, exact recovery with probability at least two thirds requires and suffices to use order $n^5\log n$ independent observations in the worst case. A separate result identifies precisely the information retained when the subset size is fixed.
\end{abstract}

\section{An experiment with one recorded length}

Consider a row of marks on a ruler. A device selects some of them, scans from the left until it reaches the second selected mark, and reports the distance since the first. It discards the number selected and the positions of both marks. Even this one length carries information about direction. A pair near the left end has many possible completions to a larger sample. A pair ending at the last mark has none.

To see why direction matters, take the two sets in Bloom's counterexample \cite{bloom},
\[
 (0,1,4,10,12,17),\qquad (0,1,8,11,13,17).
\]
Their unordered pairwise distances agree with multiplicities. In the first row the distance 13 occurs from 4 to 17. In the second it occurs from 0 to 13. Only the latter pair can start a triple, and there is exactly one way to finish it. A device that sometimes samples three marks can therefore distinguish the rows even if it suppresses every length below 13.

This example poses two questions. Can the bias associated with scanning in one direction resolve \emph{every} such ambiguity? If the device reports only the longest gaps, how much frequency information must survive sampling noise? Both questions depend on the precise normalization of the data.

\lead{Model.}
Fix $n\ge3$ and $L>0$. Work with sets
\[
 X=\{0=x_0<x_1<\cdots<x_{n-1}=L\}.
\]
Translation has been removed. The orientation of the line is known, so a reflected set can represent a different answer. Draw $K$ with known probabilities $\pi_k$ on $2,\ldots,n$, then choose a uniform $K$-subset of $X$. Write $D$ for its first spacing. One observation is $D$ if $D>L/2$ and a single symbol $\bot$ otherwise. We use the profile
\[
 H_X(d)=\Pr_X(D=d),\qquad L/2<d\le L.
\]
Every omitted coordinate in this interval is zero. In particular we divide counts by the number of trials, including trials that return $\bot$. Conditioning on a successful report would change the scale separately for each set.

The distance between two profiles is the largest absolute difference of their long-gap probabilities. The symbol $\bot$ is excluded from this norm. Its mass is available by subtraction when the exact profile is known. In the statistical experiment we allow estimators to use the whole record, including that symbol.

\lead{Results.}
Put $C_k=\binom nk$, $a=\pi_2/C_2$, $b=\pi_3/C_3$ and $Z=C_2+C_3$. We will show that
\begin{equation}\label{margin}
 \min_{X\ne Y}\|H_X-H_Y\|_\infty=\min(a,b).
\end{equation}
The minimum ranges over sets with the prescribed size and span. The equality includes laws with zero separation. It implies a sharp robustness guarantee even though we impose no minimum spacing on the marks. This is possible because the error model perturbs frequencies at exact length labels. An arbitrarily small displacement of a label can have a large cost in this norm.

We then optimize \eqref{margin}, address fixed-size samples, and derive matching bounds on the number of observations for the maximizing design. The lower bound places a single varying count on top of a large common frequency at each of many potential locations. The ability to hide this count explains the gap between the cost of seeing a rare outcome and that of reconstructing the row.

\lead{Context.}
The turnpike problem asks for sets with a prescribed multiset of interpoint distances. Lemke, Skiena and Smith \cite{lss} survey reconstruction questions of this type. Huang and Dokmani\'c \cite{hd} study reconstruction from distance distributions, including noisy observations. Here the scan assigns different probabilities to pairs with the same length according to their position. Work on reconstructing subsets of the reals from configurations \cite{rs} gives another point of comparison. A translated triple retains two spacings. In our experiment its second spacing disappears before the data are aggregated. The arguments below concern this particular observation rule. We make no priority claim for the broader reconstruction problem.

\section{Encoding a pair by its right endpoint}

For a pair $x_i<x_j$ write $r=n-1-j$. There are $r$ marks strictly after its right endpoint. To make this pair the first two selected marks we must omit every other mark up to and including $x_j$ and choose the remaining $k-2$ marks from those $r$. Consequently its contribution at $d=x_j-x_i$ is
\begin{equation}\label{weights}
 w_r=\sum_{k=2}^n\frac{\pi_k}{C_k}\binom r{k-2},
 \qquad 0\le r\le n-2,
\end{equation}
with out-of-range binomial coefficients equal to zero. Contributions add even when lengths coincide, since each subset has exactly one initial pair. Summing over all pairs counts every possible sample once. In particular
\[
 w_0=a,\qquad w_1=a+b,\qquad w_r\ge a+rb.
\]
The term $w_1$ is unaffected by any choices involving four or more marks. This observation will control the upper bound on the margin.

\lead{Inward coordinates.}
Write
\[
 U=\{x_i:x_i<L/2\},\qquad
 V=\{L-x_j:x_j>L/2\}.
\]
Both sets start at zero. A mark at the midpoint belongs to neither. A long pair must join opposite sides, and its deficit from the span is the sum of its two inward coordinates. For $v\in V$ define
\[
 h(v)=\#\{v'\in V:v'<v\}.
\]
All marks to the right of $L-v$ lie on the right half, so $h(v)$ equals the rank $r$ used in \eqref{weights}. Thus for $0\le t<L/2$ we have
\begin{equation}\label{conv}
 F(t):=H_X(L-t)=
 \sum_{\substack{u\in U,\ v\in V\\u+v=t}} w_{h(v)}.
\end{equation}
This is a truncated convolution with one factor weighted by rank. Although the ranks depend on the unknown set, the rank of a proposed new right coordinate is known as soon as the earlier coordinates have been determined.

\begin{lem}\label{digit}
Suppose $w_0=a\ge\delta>0$ and $w_j\ge a+\delta$ for all positive ranks in range. Given the two sets strictly below a positive deficit $t<L/2$, the value $F(t)$ determines both membership decisions at $t$. Distinct decisions give values at least $\delta$ apart.
\end{lem}
\begin{proof}
Compute the part already explained by earlier coordinates,
\[
 B(t)=\sum_{\substack{u+v=t\\0<u\in U,\ 0<v\in V}} w_{h(v)}.
\]
Every positive summand coordinate is smaller than $t$. All ranks used in the sum are therefore known. Set $j=\#(V\cap[0,t))$. This number is at least one since $0\in V$. A left coordinate at $t$ pairs with the right endpoint and contributes $a$. A right coordinate pairs with the left endpoint and contributes $w_j$. The two new coordinates cannot pair with each other at this deficit. Their sum would be $2t$. Hence the residual is one of
\[
 \begin{array}{c|cccc}
 \text{membership}&\text{neither}&U\text{ only}&V\text{ only}&\text{both}\\ \hline
 F(t)-B(t)&0&a&w_j&a+w_j .
 \end{array}
\]
The consecutive differences are $a,w_j-a,a$, each at least $\delta$. If all marks have already been assigned, only the first decision is feasible and no further weight is needed.
\end{proof}

\begin{prop}\label{lower}
Under the hypotheses of Lemma~\ref{digit}, distinct rows have profiles separated by at least $\delta$.
\end{prop}
\begin{proof}
If both inward sets agree, the only missing information is whether the midpoint is present. Its indicator equals $n-|U|-|V|$, so the rows coincide. Otherwise choose the least coordinate at which either membership differs. It exists because the union of the four sets is finite. It is positive because both endpoints are fixed. At this coordinate the two earlier contributions and the prospective right rank agree. Lemma~\ref{digit} now gives the bound.
\end{proof}

There is no induction over a continuum in this argument. The least disagreement is taken over finitely many actual coordinates, even if the marks occur at irrational positions. The same proof applies to unnormalized counts and will be useful when the sampling rule fixes $K$.

\section{Sharp examples and experimental design}

\begin{thm}\label{sharp}
For every law of $K$ the minimum in \eqref{margin} equals $\min(a,b)$. In particular the censored profile identifies every row of size $n$ and span $L$ exactly when both pairs and triples receive positive probability.
\end{thm}
\begin{proof}
For $a,b>0$ use Proposition~\ref{lower} and \eqref{weights} with $\delta=\min(a,b)$. If either value vanishes, nonnegativity supplies the lower bound.

To attain the two candidate distances, first take $L=8n$. Keep the endpoints and all integers from $3n$ through $4n-4$, inclusive. This interior block has $n-3$ marks and is empty for $n=3$. Complete the row by adding one of
\[
 2n,\qquad 2n+1,\qquad 6n.
\]
Call the resulting rows $X,Y,W$ in that order. In each row the distance between any two interior marks is less than $4n$. Every common interior mark contributes only its long distance to the final endpoint, with weight $a$. The endpoint pair itself also contributes $a$ in all rows.

After removing these common contributions, the profiles each have a single possible spike. Writing $\mathbf e_d$ for a unit mass at $d$, the three remainders are
\[
 a\mathbf e_{6n},\qquad a\mathbf e_{6n-1},
 \qquad (a+b)\mathbf e_{6n}.
\]
Indeed the mark at $6n$ has just one successor. It follows that $X,Y$ have distance $a$ and $X,W$ have distance $b$. Rescaling the ruler preserves all probabilities and the strict half-span test. This gives both examples for arbitrary $L$.
\end{proof}

The sharp pairs also determine the best uniform radius for arbitrary additive errors on long bins. Below $\delta/2$, at most one profile can be consistent with a given observation by the triangle inequality. At radius $\delta/2$ the arithmetic mean of a closest pair is consistent with both. This observation is itself a legitimate probability vector after averaging the censor masses. The argument concerns worst-case errors, independent of how likely that midpoint would be as an empirical histogram.

\begin{cor}\label{design}
The largest separation is $1/Z$, where
\[
 Z=\binom{n+1}{3}=\frac{n(n^2-1)}6.
\]
The unique maximizing size law is
\[
 \pi_2=\frac{3}{n+1},\qquad \pi_3=\frac{n-2}{n+1},
 \qquad \pi_k=0\quad(k\ge4).
\]
\end{cor}
\begin{proof}
For $\delta=\min(a,b)$ we have
\[
 1\ge C_2a+C_3b\ge(C_2+C_3)\delta.
\]
Equality throughout requires all probability to be spent on pairs and triples and $a=b$. Both coefficients are positive. Solving these conditions yields the displayed law, which attains equality by Theorem~\ref{sharp}.
\end{proof}

\lead{A sentinel implementation.}
Append one special object after the last mark and choose a uniform triple from the enlarged row. If the object is selected, the first two marks form a uniform pair. Otherwise we get a uniform triple of real marks. Each particular pair with the sentinel and each ordinary triple has probability $1/Z$. The physical position of the sentinel never enters the reported length. In counts scaled by $Z$, a pair with $r$ successors has weight $r+1$.

For the exact distribution the largest observed length is $L$, and its mass is $1/Z$. As $Z$ is strictly increasing with $n$, the exact sentinel profile even encodes the size. Inferring these parameters from a finite record is a separate issue. We supply them to the estimators below.

\lead{Can the cutoff be raised?}
For any $1/2<c<1$, put all $n-2$ interior marks in the open interval $((1-c)L,cL)$. Their distances to either endpoint are below $cL$ and their mutual distances are below $(2c-1)L<cL$. Only the endpoint pair can report above the cutoff. Its probability is independent of every interior position. Thus no size law gives uniform recovery after this change. At the half-span boundary the open interval collapses to a single candidate location, precisely the one recovered by counting.

\section{Decoding without a prescribed grid}

For exact inputs one can avoid scanning empty positions altogether. Represent a finite profile by an ordered dictionary indexed by deficits, deleting entries of value zero. Initially record zero in each inward set and remove its expected count $a$ at deficit zero. Throughout the algorithm the dictionary stores the observed profile minus the contribution of every pair whose two coordinates have been recorded.

\begin{prop}
For a valid exact profile with $a,b>0$, the following procedure reconstructs the row in $O(n^2\log n)$ arithmetic and comparison operations using $O(n^2)$ storage.
\end{prop}
\begin{proof}
While the dictionary is nonempty, read its smallest key $t$ and value $q$. Let $j$ be the current size of the right set. Compare $q$ with $a,w_j,a+w_j$ and insert the corresponding coordinate or coordinates. On inserting a left coordinate, subtract its contribution against every recorded right coordinate. On inserting a right coordinate, subtract against every recorded left coordinate. Ignore sums at least $L/2$. When inserting both, process the left one first. The second insertion then charges their mutual pair exactly once, even when $2t<L/2$.

To verify the choice of key, suppose $s$ is the smallest inward coordinate still missing. Every uncharged pair contains a missing coordinate and has deficit at least $s$. Pairing a missing coordinate at $s$ with the opposite endpoint produces a strictly positive contribution at $s$. Thus the minimum key is exactly $s$. All recorded positive coordinates are strictly smaller at the start of the step, so Lemma~\ref{digit} gives the required decision. Previously assigned right ranks never change.

Once the dictionary is empty, the same endpoint argument excludes any missing coordinate below half the span. Add the midpoint if one mark remains to be placed. Each pair is charged at most once and each dictionary change costs $O(\log n)$ using a balanced search tree with at most $\binom n2$ keys. Pascal's recurrence and \eqref{weights} require at most quadratic preprocessing. This counts operations on exact numbers and makes no assertion about their bit lengths.
\end{proof}

An implementation for untrusted profiles can reject negative residuals, an impossible digit, a wrong endpoint mass or an inconsistent final size. It can also recompute the profile from the candidate row and check equality. If the input contains more than $\binom n2$ distinct long lengths it is already impossible.

\lead{Perturbed counts.}
The minimum-key rule is sensitive to small spurious positive entries. For finite noisy input $\widehat F$ instead visit all its positive deficit labels with nonzero reported value in increasing order. Initialize the endpoints from the supplied span. At a visited label subtract the contribution computed from the previously decoded coordinates, ignoring all earlier measurement errors. Choose the closest of the four possible residual values, including zero. Once $n$ marks have been decoded no more insertions are necessary.

If $\|\widehat F-F\|_\infty<\delta/2$, every actual positive inward coordinate occurs on this list. Its endpoint contribution alone is at least $\delta$. Inductively the earlier coordinates are correct, so the subtracted quantity is exact and the error in the residual is just the error in the current bin. Lemma~\ref{digit} makes the nearest choice unique. In particular an extra label with no true contribution causes no insertion. Finish by counting as before. This argument also handles absent labels whose true mass is zero. It requires no rounding of distances to a preselected lattice.

\subsection*{A row with a collision at the decision point}

Take $X=(0,1,3,6,9,10,12)$ with the sentinel design. Here $Z=56$. The inward sets are $U=\{0,1,3\}$ and $V=\{0,2,3\}$. In units of $1/56$ the endpoint bin has count one. The remaining steps are shown below. The proposed right weight is evaluated before each decision.
\begin{center}
\begin{tabular}{rrrrrl}
\toprule
$t$&$56F(t)$&$56B(t)$&Residual&$56w_j$&Insert\\
\midrule
1&1&0&1&2&Left\\
2&2&0&2&2&Right\\
3&6&2&4&3&Both\\
4&3&3&0&4&Neither\\
5&2&2&0&4&Neither\\
\bottomrule
\end{tabular}
\end{center}
At $t=3$ the earlier left coordinate 1 pairs with right coordinate 2. That right coordinate has one predecessor in inward order and therefore carries count two. The remaining four units are one for the left and three for the right. At $t=4$ the pair $(1,3)$ explains the whole bin. At $t=5$ the pair $(3,2)$ does the same. Six marks have been recovered, forcing the seventh to be 6. The pair $(3,3)$ lands exactly at the excluded boundary. Its absence causes no ambiguity.

The long counts sum to 15. A record consisting only of the long observations, with the original number of trials lost, would present these counts in units of $1/15$. The nearest-value calculation above uses units of $1/56$.

\section{What a fixed subset size reveals}

A law supported at a single $k\ge3$ has zero margin for the full row. There is nevertheless an exact description of the information in the \emph{uncensored} first-gap distribution. In this section the device reports every length and $n,k$ are known. The original span need not be supplied.

\begin{thm}\label{prefix}
Let $3\le k\le n$ and $m=n-k+2$. Two rows have identical first-gap distributions for uniform $k$-subsets if and only if their first $m$ marks agree up to translation.
\end{thm}
\begin{proof}
A second selected mark must have at least $k-2$ successors. Its index is therefore at most $m-1$. The number of completions depends only on the index, so the prefix determines the distribution regardless of the positions of the final $k-2$ marks.

Conversely the largest possible first spacing is $A=x_{m-1}-x_0$. Selecting the two extreme prefix marks and every later mark realizes it. Read $A$ from the support and multiply all probabilities by $C_k$. For a second mark with $h$ successors inside the prefix, its weight in this histogram is
\[
 q_h=\binom{h+k-2}{k-2}.
\]
It has those $h$ successors and a further $k-2$ beyond the prefix. In particular $q_0=1$, and $q_h\ge k-1\ge2$ for $h\ge1$. Restrict the histogram to lengths above $A/2$. Proposition~\ref{lower} applied to this prefix with separation one proves uniqueness. If $m=2$, the span alone gives the two marks.
\end{proof}

The cutoff in this proof uses the recoverable prefix span. Using half the original span can erase the entire informative portion of the histogram when the last few marks are remote.

\begin{cor}
Suppose both the first-gap and last-gap marginal laws are given, with no pairing between observations. They determine every row up to translation exactly when $n\ge2k-3$.
\end{cor}
\begin{proof}
Reflecting the order turns the last gap into the first. Thus we know a prefix and a suffix, each of size $m$, each in its own coordinates. They overlap precisely when $2m\ge n+1$. In that case the first suffix mark is the known prefix mark of index $n-m$. Aligning it determines the translation of the suffix and covers the row. Substitution gives $n\ge2k-3$.

When $2m\le n$ the blocks are disjoint. Translate the suffix a positive distance to the right, fixing all remaining marks. Both marginals stay fixed by Theorem~\ref{prefix}, whereas the full span changes.
\end{proof}

For triples the prefix omits only the last mark. The largest last gap is $x_{n-1}-x_1$, attained by selecting indices $0,1,n-1$. Adding that one number to the recovered $x_1$ locates the last mark. Thus in this case one endpoint of the second marginal's support suffices.

\section{From frequencies to independent trials}

Return to the censored sentinel experiment. Let $N_*(n,L)$ be the smallest number of independent trials for which some estimator recovers each admissible row exactly with probability at least $2/3$. The estimator knows $n,L$ and receives the censor symbols. It may use independent randomness.

\begin{thm}\label{samples}
Uniformly over $L>0$, as $n$ tends to infinity,
\[
 N_*(n,L)=\Theta(n^5\log n).
\]
\end{thm}

\subsection{An upper bound using the largest bin}

Fix a distance $d$. For each possible second mark there is at most one first mark at that distance. Thus a bin probability $p$ satisfies
\[
 p\le\frac1Z\sum_{r=0}^{n-2}(r+1)
 =\frac{C_2}{Z}=\frac3{n+1}=:u.
\]
A bound based only on the fact that probabilities are at most one would lose a factor of order $n$.

For completeness let $Y$ indicate a hit in this bin. For $|z|\le1$, the exponential series gives $e^z\le1+z+z^2$ since the absolute tail starting at degree two is bounded by $(e-2)z^2$. For $|\lambda|\le1$ it follows that
\[
 \E e^{\lambda(Y-p)}
 \le 1+\lambda^2 p(1-p)\le e^{u\lambda^2}.
\]
Apply Markov's inequality to the product over $N$ independent observations, first with $\lambda=\epsilon/(2u)$ and then with its negative. For $0<\epsilon\le2u$ the empirical fraction $\widehat p$ satisfies
\[
 \Pr(|\widehat p-p|\ge\epsilon)
 \le 2\exp\left(-\frac{N\epsilon^2}{4u}\right).
\]
Only the at most $C_2$ true length labels can be observed. This union bound includes positive bins missed entirely by the sample. All other long bins have empirical mass zero with certainty. Choosing $\epsilon=1/(2Z)$, the perturbed decoder succeeds with probability at least $1-\eta$ whenever
\begin{equation}\label{upper}
 N\ge16uZ^2\log(2C_2/\eta),\qquad 0<\eta<1 .
\end{equation}
For $\eta=1/3$ this gives the asserted upper order. The estimator can return an arbitrary admissible row if an inconsistent empirical input prevents completion.

\subsection{Hiding one count in many heavy bins}

The lower bound needs many rows that disagree only at bins already carrying substantial mass. Write
\[
 n=3m+3+e,\qquad e\in\{0,1,2\},
\]
and take $m\ge2$. Scale the span to $14m$. All intervals of coordinates in the following construction include their integer endpoints. Use the common inward sets
\[
 \begin{split}
 U_0&=\{0\}\cup\{1,\ldots,e\}\cup\{3m+1,\ldots,5m\},\\
 V&=\{0\}\cup\{2m,\ldots,3m-1\}.
 \end{split}
\]
The first small block is empty for $e=0$. For each $t$ in $T=\{6m,\ldots,7m-1\}$ add $t$ to $U_0$ to form $U_t$. The actual row consists of $U_t$ and the marks $14m-v$ for $v\in V$. These halves are disjoint and their sizes sum to $n$.

\begin{lem}
In units of $1/Z$, the row indexed by $t$ has long count
\[
 S+\mathbf 1_{\{s=t\}},\qquad S=\frac{m(m+3)}2,
\]
at every deficit $s\in T$. All other observed probabilities, including the censor probability, are independent of $t$.
\end{lem}
\begin{proof}
Right ranks are fixed throughout the family. For every $s\in T$ and every positive $v\in V$,
\[
 3m+1\le s-v\le5m-1.
\]
The required left partner therefore exists in the common block. The weights for these right coordinates run from 2 through $m+1$, summing to $S$. No common left coordinate equals $s$, so the right endpoint adds nothing to this baseline.

The moving mark can contribute a long pair only with the right endpoint. Every other sum involving it is at least $6m+2m>7m$. It therefore adds one count at deficit $t$ and nowhere else in the visible range. The sum of the visible masses is constant, proving the assertion for the censor symbol as well.
\end{proof}

For example, with $m=3$ and $e=0$ the common positive left block is $10,\ldots,15$ and the positive right offsets are $6,7,8$. The three candidate deficits are $18,19,20$. Each has baseline $2+3+4=9$. The three possible count vectors are permutations of $(10,9,9)$, with identical data outside those locations. The same construction allows the baseline to grow quadratically while the increment stays fixed.

\subsection{A testing inequality}

Write $P_t$ for the single-observation law and $Q=P_{6m}$ for a fixed member of the family. All these laws have common support. On that support let $R_t=P_t/Q$. At most two probabilities differ from $Q$, each by $1/Z$ in absolute value, and the reference mass at either location is at least $S/Z$. Hence
\[
 \E_Q R_t^2
 =1+\sum_y\frac{(P_t(y)-Q(y))^2}{Q(y)}
 \le1+\frac{2}{ZS}=:1+\rho.
\]
For $N$ observations the likelihood ratio is a product $R_t^{(N)}$, with second moment at most $(1+\rho)^N$ by independence. Adjoining the same independent random seed under all laws leaves this bound unchanged.

Let $E_t$ be the event that the estimator outputs row $t$. The events are disjoint. Writing $Q_N$ for the reference experiment including the seed, Cauchy--Schwarz gives
\[
 \begin{split}
 \frac1m\sum_{t\in T}P_t^{\otimes N}(E_t)
 &=\frac1m\sum_{t\in T}\E_{Q_N}[R_t^{(N)}\mathbf 1_{E_t}]\\
 &\le\frac{(1+\rho)^{N/2}}m\sum_{t\in T}\sqrt{Q_N(E_t)}\\
 &\le\frac{(1+\rho)^{N/2}}{\sqrt m}.
 \end{split}
\]
Here the probabilities on the left include the estimator's randomness. If every success probability is at least $2/3$, squaring and using $\log(1+\rho)\le\rho$ yields
\[
 N\ge\frac{ZS}{2}\log(4m/9).
\]
For large $n$, $m$ is of order $n$, $S$ of order $n^2$ and $Z$ of order $n^3$. Scaling the coordinates back to $L$ simply relabels the outcomes. This proves the lower bound and completes Theorem~\ref{samples}.

\section{Verification and scope}

\lead{Finite checks.}
The accompanying program enumerates every integer row with both endpoints present, span from 2 through 13 and at least one interior mark. The number of rows is
\[
 \sum_{\ell=2}^{13}(2^{\ell-1}-1)=8178.
\]
For each row the program compares direct subset enumeration with the rank formula for three choices of individual pair and triple counts, $(1,1)$, $(1,3)$ and $(4,1)$. It checks exact decoding and decoding with alternating signed perturbations of magnitude $(2\delta-1)/4$ in count units. The latter is strictly below half the separation. These tests use a known integer grid for the perturbed data.

The fixed-size checks range over $3\le k\le n$ and compare recovered prefixes with their actual positions. Where the overlap condition holds the program also checks alignment of the two ends. Additional tests evaluate the sharp examples for sizes 3 through 40 and the heavy-bin construction for $2\le m\le15$ with all three remainders. These finite tests check identities used in the proofs. They do not measure asymptotic sample complexity by simulation.

\lead{Formal component.}
The file \texttt{Proof.lean} treats a decision as a pair of Boolean flags. The result \texttt{separated} proves the four-value spacing inequality for natural counts. The theorem \texttt{unique} allows the earlier contribution and proposed weight to be functions of the previous decisions. It proves uniqueness of a flag sequence compatible with the same observations under an integer error bound $2e<d$, where $d$ is the guaranteed separation. Common scaling can represent nonnegative rational observations and counts in this formulation. The lemmas \texttt{optimal} and \texttt{rankGap} check the budget inequality and a rank increment inequality. The geometric reduction, the sparse implementation, the equality cases for probability laws and the statistical bounds are proved in the text and are outside the formalization.

\lead{Further questions.}
The sentinel law maximizes a deterministic separation. A different law can change both the separation and the mass on which an extra count must be detected. Optimizing the number of trials over all size laws remains a separate question. The lower bound also uses censoring in an essential way. Retaining short lengths would reveal other distances involving the moving mark. Quantifying that extra information would require a comparison of the full observation laws.

A second question concerns rounded lengths. Distinct sums in \eqref{conv} can fall into the same rounded bin, and subtracting a previously recovered pair then requires knowing its correct bin. A useful extension would specify a spacing condition on the sums and estimate how much coordinate uncertainty the sequential procedure can tolerate.

\lead{Provenance.}
This manuscript, its proofs and accompanying programs were AI-generated under the direction of contributor Jaden Wong. No human review is claimed.


\begin{thebibliography}{9}
\bibitem{bloom}
G.~S. Bloom.
\href{https://doi.org/10.1016/0097-3165(77)90013-9}{A counterexample to a theorem of S.~Piccard}.
\emph{Journal of Combinatorial Theory, Series A} 22 (1977), 378--379.
\bibitem{lss}
P. Lemke, S.~S. Skiena and W.~D. Smith.
\href{https://archive.dimacs.rutgers.edu/archive/TechnicalReports/abstracts/2002/2002-37.html}{Reconstructing sets from interpoint distances}.
DIMACS Technical Report 2002-37.
\bibitem{hd}
S. Huang and I. Dokmani\'c.
\href{https://arxiv.org/abs/1804.02465}{Reconstructing point sets from distance distributions}.
arXiv:1804.02465.
\bibitem{rs}
A.~J. Radcliffe and A.~D. Scott.
\href{https://doi.org/10.37236/1452}{Reconstructing subsets of reals}.
\emph{Electronic Journal of Combinatorics} 6 (1999).
\end{thebibliography}
\end{document}